\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Sai Vemprala},pdftitle={Mixmaster universes have no continuous extension}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Mt}{\widetilde{M}}
\newcommand{\gt}{\tilde{g}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\tp}{\mathsf{T}}
\newcommand{\tm}{t_-}
\newcommand{\tpl}{t_+}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ad}{ad}
\title{Mixmaster universes have no continuous extension}
\author{Sai Vemprala}
\date{1 January 2027 (draft)}

\begin{document}
\maketitle

\begin{abstract}
No continuous Lorentzian metric can extend a vacuum Mixmaster universe through its Big Bang or Big Crunch. We prove this for the maximal globally hyperbolic developments of all non-Taub--NUT left-invariant vacuum Bianchi IX data on the three-sphere and on its quotients by finite groups of left translations. The extension needs no field equation or causality condition.

Consider diagonal vacuum Bianchi class A models on compact left quotients with expansion tending to positive infinity at the past end. One sequence approaching a Kasner state with three distinct exponents rules out a past extension. For non-Taub vacuum IX, Ringstr\"om's attractor theorem and a short argument along the flow supply such a sequence at each end. For vacuum VIII, such a limit at the singular end gives full inextendibility of the maximal development on a compact left quotient.

For types VIII and IX the past criterion extends to orthogonal perfect fluids with density $\rho\ge0$, pressure $(\gamma-1)\rho$ and $2/3<\gamma<2$, if density divided by squared expansion tends to zero along the same sequence. Under the expansion hypothesis it covers generic IX fluids in Ringstr\"om's sense.

The proof compares time separations. Suppose a timelike curve extends smoothly to the boundary and remains timelike there. Centre embedded charts along the curve towards that endpoint, with scales tending to zero. If the rescaled metrics converge locally in $C^2$ on a fixed domain to a Lorentzian metric with compatible time coordinate, the limit has a nonconstant causal geodesic segment with zero transverse tidal form. No vacuum Kasner metric with three distinct exponents admits such a segment.

AI systems found and refereed the proof. We incorporated two independent AI reviews of the rewrite. No human expert has read the proof. A Lean formalisation of the local argument is in progress. No proof in this version is machine-checked.
\end{abstract}

\section{Introduction}

\subsection{The result}

On the simply connected spatial cover of a vacuum Bianchi IX universe, $SU(2)$ acts transitively by left translations on the slices $S^3$. Compact left quotients inherit a locally homogeneous metric. The Mixmaster picture of Belinski\u{\i}, Khalatnikov and Lifshitz \cite{BKL70} and Misner \cite{Mis} describes successive epochs near a singularity, with scale factors approximated in each epoch by a Kasner metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ and with changing exponents. For the exact vacuum IX flow, \cite[Theorem~2.4]{Era} gives the Gauss frequencies of finite blocks of era lengths for almost every trajectory. In a different setting Le Floch and LeFloch \cite[Theorems~1.1 and~8.12]{LF} obtain BKL oscillations for specified observer sets with positive probability under a measure on vacuum Gevrey data and exclude $C^2$ continuation along observers satisfying their rolling bounds. We need only a statement about limit points. In the exceptional Taub--NUT family, two scale factors agree and the classical Taub development on $S^3$ extends smoothly across Cauchy horizons \cite[Sections~1 and~5]{CR}.

Ringstr\"om proved curvature blow-up at both ends and $C^2$-inextendibility for the other vacuum Bianchi IX developments on the simply connected cover \cite[Theorem~1]{R00}. Curvature blow-up alone does not decide whether an extension with a continuous metric exists. Our definition adapts Sbierski's formulation for Schwarzschild \cite[Definition~2.15]{S18}. This is the regularity question in the $C^0$ version of strong cosmic censorship.

\begin{definition}\label{def:ext}
Let $M$ be a smooth Hausdorff manifold with a Lorentzian metric $g$ of class at least $C^2$. A \emph{$C^0$-extension} of $(M,g)$ is a smooth isometric embedding $\iota:M\to\Mt$ into a smooth Hausdorff manifold $\Mt$ of the same dimension with a continuous Lorentzian metric $\gt$, such that the topological boundary $\partial\iota(M)$ of the image is not empty. If there is none, $(M,g)$ is \emph{$C^0$-inextendible}.

Let $(M,g)$ be time-oriented. A \emph{past witness} is a smooth curve $\sigma:[0,1]\to\Mt$ that is timelike at every parameter including $0$ and $1$, with $\sigma(0)\in\partial\iota(M)$ and $\sigma((0,1])\subset\iota(M)$, such that $\iota^{-1}\circ\sigma$ is future directed on $(0,1]$. A \emph{future witness} is defined in the same way with $\sigma(1)\in\partial\iota(M)$ and $\sigma([0,1))\subset\iota(M)$. We call $(M,g)$ \emph{past $C^0$-inextendible} if no $C^0$-extension has a past witness.
\end{definition}

Nothing is assumed about $(\Mt,\gt)$ beyond this: no time orientation, no causality condition, no second countability, no differentiability of $\gt$, no field equation. For time-oriented $M$, every $C^0$-extension has a past witness or a future witness (Lemma~\ref{lem:two}).

\medskip
\noindent\emph{Bianchi class A.} Let $G$ be a simply connected three-dimensional Lie group with a basis $e_1,e_2,e_3$ of left-invariant vector fields such that
\begin{equation}\label{eq:brackets}
[e_j,e_k]=\nu_i\,e_i\qquad\text{for }(i,j,k)\text{ a cyclic permutation of }(1,2,3),\qquad\nu_i\in\{-1,0,1\}.
\end{equation}
Up to the order of the indices and a common sign, the triples $(\nu_1,\nu_2,\nu_3)$ are $(0,0,0)$, $(1,0,0)$, $(0,1,-1)$, $(0,1,1)$, $(-1,1,1)$ and $(1,1,1)$: the Bianchi types I, II, VI$_0$, VII$_0$, VIII and IX. For type IX, $G=SU(2)=S^3$, and for type VIII, $G$ is the universal covering group of $SL(2,\R)$. Let $\Gamma\subset G$ be a discrete subgroup, acting on $G$ by left translations, such that $N=\Gamma\backslash G$ is compact. The vector fields $e_i$ and their dual one-forms $\xi^i$ descend to $N$.

\begin{definition}\label{def:class}
The class $\cX$ consists of the spacetimes
\begin{equation}\label{eq:metric}
M=(\tm,\tpl)\times N,\qquad g=-\dd t^2+\sum_{i=1}^3a_i(t)^2\,(\xi^i)^2,
\end{equation}
with $N$ as above, $-\infty\le\tm<\tpl\le\infty$ and smooth functions $a_i:(\tm,\tpl)\to(0,\infty)$, time-oriented by $\partial_t$, such that $\Ric(g)=0$ and
\[
\theta(t)=\sum_iH_i(t)\longrightarrow+\infty\quad(t\downarrow\tm),\qquad H_i=\frac{a_i'}{a_i}.
\]
For $t$ close to $\tm$ we put
\begin{equation}\label{eq:norm}
\pi_i=\frac{H_i}{\theta},\qquad n_i=\frac{|\nu_i|\,a_i}{a_ja_k\,\theta}\qquad((i,j,k)\text{ a permutation of }(1,2,3)).
\end{equation}
A triple $p=(p_1,p_2,p_3)$ is a \emph{Kasner limit point} of $(M,g)$ if there are times $t_m\downarrow\tm$ with
\[
\pi_i(t_m)\to p_i\qquad\text{and}\qquad n_i(t_m)\to0\qquad(i=1,2,3).
\]
\end{definition}

For the fluid variant below we include $\rho(t_m)/\theta(t_m)^2\to0$ in the meaning of a Kasner limit point. The numbers $\pi_i$ are the momentary Kasner exponents, and the $n_i$ measure the spatial curvature on the scale of the expansion. At a Kasner limit point $\sum_ip_i=\sum_ip_i^2=1$ (Lemma~\ref{lem:algebra}). Nothing is assumed about the solution between the times $t_m$.

\begin{theorem}[Criterion]\label{thm:X}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every spacetime of the class $\cX$ that has a Kasner limit point with three distinct entries is past $C^0$-inextendible.
\item The same holds for types VIII and IX if the condition $\Ric(g)=0$ is replaced by Einstein's equations $\Ric(g)-\frac12R_g\,g=T$ for an orthogonal perfect fluid, $T=\rho\,\dd t^2+(\gamma-1)\rho\sum_ia_i^2(\xi^i)^2$ with $\rho\ge0$ and $\frac23<\gamma<2$, provided that also $\rho(t_m)/\theta(t_m)^2\to0$ along the sequence $(t_m)$ of the limit point.
\end{enumerate}
\end{theorem}

\begin{theorem}[Mixmaster]\label{thm:IX}
Let $(h,k)$ be left-invariant initial data for the vacuum Einstein equations on $SU(2)$ that are not of Taub--NUT type, and let $\Gamma\subset SU(2)$ be a finite subgroup. Then the maximal globally hyperbolic development of the induced data on $\Gamma\backslash SU(2)$ is $C^0$-inextendible. In particular this holds on $S^3$.
\end{theorem}

Here initial data are of Taub--NUT type if, in a left-invariant orthonormal frame that diagonalises the structure constants and $k$ simultaneously, two of the structure constants agree and the corresponding two eigenvalues of $k$ agree \cite[Definition~2]{R00}. Theorem~\ref{thm:IX} turns the $C^2$ statement of \cite[Theorem~1]{R00} for Bianchi IX into a $C^0$ statement. On $S^3$ the Taub--NUT exception is necessary \cite{CR}.

\begin{theorem}[Bianchi VIII]\label{thm:VIII}
Let $(h,k)$ be left-invariant vacuum initial data of Bianchi type VIII, and let $\Gamma$ be a discrete subgroup of the universal covering group $G$ of $SL(2,\R)$ with compact quotient. If the homogeneous development of the data has a Kasner limit point with three distinct entries at its singular end (measured in the expanding time orientation), then the maximal globally hyperbolic development of the induced data on $\Gamma\backslash G$ is $C^0$-inextendible.
\end{theorem}

\begin{corollary}[Mixmaster with matter]\label{cor:fluid}
Let $(M,g)$ be a diagonal type IX spacetime on a compact left quotient as in \eqref{eq:metric}, with the orthogonal fluid of Theorem~\ref{thm:X}\,\textup{(b)}. Assume $\theta(t)\to+\infty$ as $t\downarrow\tm$. No Kasner limit point is assumed. If the solution of the equations of Wainwright and Hsu that belongs to it is generic in the sense of Ringstr\"om \cite[Definition~4.3]{R01}, then $(M,g)$ is past $C^0$-inextendible.
\end{corollary}

The argument behind Theorem~\ref{thm:X} is a statement about arbitrary spacetimes. It needs the rescaled metrics to converge along one sequence of scales only.

\begin{theorem}[Local criterion]\label{thm:O}
Let $(M,g)$ be a smooth Hausdorff manifold of dimension $n+1\ge2$ with a time-oriented Lorentzian metric of class $C^2$, and let $\beta:(0,b]\to M$ be a smooth future directed timelike curve. Suppose that there are parameters $z_m\downarrow0$, numbers $s_m>0$ with $s_m\to0$, an open neighbourhood $U\subset\R^{1+n}$ of the point $o=(1,0)$, with coordinates $(u,y)$, and smooth embeddings $\Phi_m:U\to M$ such that
\[
\Phi_m(o)=\beta(z_m)\qquad\text{and}\qquad g_m:=s_m^{-2}\,\Phi_m^*g\ \longrightarrow\ g_\infty\quad\text{in }C^2_{\mathrm{loc}}(U),
\]
where each $g_m$ has the time orientation pulled back from $M$ by $\Phi_m$, $g_\infty$ is a Lorentzian metric for which $\dd u$ is timelike at $o$, and where $\dd u>0$ on the future directed causal vectors of $g_m$ at $o$ for all large $m$. Orient $g_\infty$ near $o$ by increasing $u$. If there is a $C^0$-extension $\iota:M\to\Mt$ in which $\iota\circ\beta$ extends to a smooth curve $\sigma$ on $[0,b]$ that is timelike at $0$, with $\sigma(0)\in\partial\iota(M)$, then for every sufficiently small $\lambda>0$ there is a nonconstant future directed causal geodesic $\gamma:[0,1]\to U$ of $g_\infty$ from $o$ to a point with $u=1+\lambda$ such that
\begin{equation}\label{eq:O}
g_\infty\bigl(R_\infty(X,\dot\gamma)\dot\gamma,X\bigr)=0\qquad\text{for all }X\perp\dot\gamma\text{, at every point of }\gamma .
\end{equation}
\end{theorem}

The geodesic $\gamma$ may be null. Condition \eqref{eq:O} says that the transverse tidal form vanishes. In the null case this form descends to the screen $\dot\gamma^\perp/\R\dot\gamma$. It imposes no initial relative velocity on neighbouring geodesics.

\subsection{Idea of the proof}\label{sec:idea}

Choose coordinates in which the continuous metric of an extension is Minkowskian at the endpoint. On shrinking boxes, two constant cone bounds squeeze its timelike separations. We need both bounds because even a small change of metric can move a nearly null direction across the light cone.

Take two points $A\ll Q$ on the witness near its endpoint. In a chart rescaled by $s_m$, the length of a timelike path in a small ball is bounded by the length of a selected short geodesic in a larger ball. The squared separation of that branch is $C^2$ in the endpoints. A timelike deformation confines paths between the tips to a small box in the extension. In the reverse direction a second deformation lifts polygonal paths inside the narrower cone back into the chart. For timelike ordered pairs that stay uniformly inside the diamond in the sense of Section~\ref{sec:compare}, with converging normalised images, the squared geodesic separation divided by that of the tips therefore tends to the Minkowski expression for their limiting images.

The Minkowski expression is a quadratic polynomial. Applied to three points on the geodesic from $A$ to $Q$ and a fourth point next to it, this forces a second difference of the transverse Hessian of the squared distance of the limit metric to vanish, and hence the Hessian to be affine on the preceding open subsegment. Its expansion for close points is $-2+\frac23h^2\cdot(\text{tidal term})+o(h^2)$, so the tidal term vanishes (Section~\ref{sec:hessian}). All this works when the geodesic from $A$ to $Q$ becomes null in the limit, which happens when the curve moves almost at the speed of light relative to the charts; the normalisation by the proper time between $A$ and $Q$ takes care of it.

For a vacuum Kasner metric with three different exponents, one of them is negative, and the tidal form of a timelike geodesic is negative on the orthogonal projection of that direction. For a null geodesic the tidal form on the two-dimensional screen would have to vanish along a segment, hence along the whole geodesic down to $u=0$ by analyticity, and there it does not (Section~\ref{sec:kasner}).

For the Bianchi applications, the normalised state $(\pi,x,w)$ converges along a sequence $t_m$ to $(p,0,0)$. Here $x$ records signed structure constants divided by the expansion and $w$ is density divided by squared expansion. The limit is an equilibrium of an autonomous system. On each fixed interval of normalised time about $\tau(t_m)$ the states therefore converge uniformly to it. In group exponential coordinates the metrics rescaled at $s_m=1/\theta(t_m)$ approach the Kasner metric. Since $a_i(t_m)/s_m\to\infty$ for all three scale factors, the charts embed for large $m$ even on the compact quotient (Section~\ref{sec:bianchi}).

Finally, for non-Taub vacuum IX at each end, Ringstr\"om's attractor theorem gives a nonflat Kasner limit point. The flow near the Kasner circle supplies one with distinct entries if necessary (Section~\ref{sec:supply}). Every extension must have a past or future witness.

\subsection{Earlier work}\label{sec:earlier}

The $C^2$-inextendibility of the non-Taub--NUT Bianchi IX and non-NUT Bianchi VIII vacuum developments is due to Ringstr\"om \cite{R00}, and the convergence of generic Bianchi IX solutions to the attractor to \cite{R01}. Sbierski \cite{S18} proved $C^0$-inextendibility for Schwarzschild. Galloway, Ling and Sbierski \cite{GLS} used timelike geodesic completeness to obstruct extensions of globally hyperbolic spacetimes. We use \cite{GLS} for the complete end of Bianchi VIII and \cite{S16} for the existence of the maximal development.

The crucial distance comparison comes from \cite[Theorem~10.3]{H1}, a preprint on prescribed oscillations whose Hexagon listing describes it as primarily AI-generated and awaiting human verification. Its proof compares four events, divides squared separations by the squared proper time between the tips and takes a second difference to make a transverse Hessian affine. The Jacobi expansion then forces zero tidal curvature along a possibly null geodesic, which is impossible for a vacuum Kasner limit with three distinct exponents. The follow-up \cite[Proposition~8.1]{Chaos} uses the same second difference with confined tubes and smooth Kasner limits to exclude accumulation at its constructed ends. In \cite[Theorem~224.1]{Stab} a single sequence of Kasner rescalings on each curve suffices to exclude accumulation at the future end of the compact constructions. In a separate argument \cite[Proposition~45.1 and Theorem~61.1]{Stab} uses a fixed-ball obstruction to local isometries into nearly Minkowskian metrics for four-dimensional vacuum models of Petrov type~I somewhere in the ball.

Theorem~\ref{thm:O} allows an arbitrary pointed Lorentzian $C^2$ limit on a fixed local domain under the stated time-coordinate condition. Starting from a smooth witness, it gives a causal segment through the base point for each sufficiently small coordinate height. We give the full local argument, including the reverse lift from the extension, and apply it to the compact Bianchi quotients. The algebra of the Kasner tidal form is as in \cite{P4}.

For confinement by homotopy see Sbierski \cite[Lemma~2.12]{S22}. In the smooth setting G\"unther \cite[Lemma~2.3]{Gu} identifies the diamond of a timelike homotopy class with a local diamond under a compact-containment condition. Gunara \cite[Lemma~3.4 and Theorem~3.5]{GK} confines a causal homotopy in a chart and bounds the supremum of lengths in a terminal class by the chart time difference times a constant. For full static products, Gunara \cite[Theorem~B]{GS} uses fixed-endpoint timelike deformations to obstruct boundary access under growth conditions on the lapse or on Killing time with lapse bounded away from zero.

Chru\'sciel and Rendall \cite[Theorems~1.1, 1.2 and~1.4]{CR} study vacuum extensions retaining the initial partial Cauchy surface. Their results include type IX censorship on $L(p,1)$ for $p=1,2$, a Taub--NUT identification under their connected-horizon hypotheses, and at least four local Killing generators for a compact locally homogeneous maximal development with a horizon. Their Proposition~2.1 studies boundary regularity for $C^{k,1}$ metrics with $k\ge1$, and Proposition~2.6 explains the distinction between global and local homogeneity on lens spaces. Here the target metric need only be continuous and the initial slice need not remain achronal there.

For types I, II, VI$_0$ and VII$_0$ the normalised vacuum limit at nonzero expansion may be a type I point or, for a stationary normalised solution, a flat VII$_0$ point \cite[Theorem~2]{R00}. Our criterion requires the specified type I limit. For exact vacuum Kasner models with a negative exponent, Miethke \cite[Theorem~4.3]{Mi} treats Euclidean space in spatial dimension at least three. On the groups themselves, Gunara \cite[Theorems~1.10 and~7.5]{GB} proves continuous inextendibility for nonflat vacuum Kasner and for the explicit vacuum Taub type II family there with $\beta\ne\gamma$. On compact Heisenberg quotients Gunara \cite[Theorem~1.1]{G} classifies past extendibility of expanding invariant vacuum developments, while \cite[Proposition~3.6 and Corollary~4.4]{G} give an obstruction using metric growth on a cover and \cite[Proposition~4.7]{G} gives a Kasner torus with shrinking diameter. The exact result for a diagonal metric on the standard torus is also in \cite[Corollary~12.2]{P4}. The local result of \cite[Theorem~1.6]{H2} concerns four-dimensional asymptotic collars with a negative coordinate exponent under the hypotheses there. We claim no priority for the exact Kasner case. We know of no earlier proof of Theorems~\ref{thm:IX} and \ref{thm:VIII}; a search cannot establish priority.

\subsection{How this paper was produced}\label{sec:method}

The statements and proofs were found by a team of AI systems (OpenAI GPT-6.3 Astra Ultra), working from a written brief, and were refereed in two rounds by separate instances of the same system. The author's AI assistant (Anthropic Claude) then checked the arguments of Sections~\ref{sec:bianchi} to \ref{sec:ends} line by line, read the statements quoted from \cite{R00,R01,GLS,S16,S22,H1} in the sources, and wrote this text. Two further independent AI referees read the rewritten draft. We incorporated their findings, including the correction of the Taub limit, the vacuum step of the bridge argument and the time orientation in the type VIII proof. No human expert has read the proofs. A Lean formalisation of the local argument is in progress. No proof in this version is machine-checked. The program \texttt{anc/mixmaster\_check.py} checks selected rational examples of algebraic identities.

\subsection{Conventions}\label{sec:conv}

Manifolds are smooth and Hausdorff. Lorentzian metrics have signature $(-,+,\dots,+)$. A timelike path is a piecewise $C^1$ path whose one-sided tangents are timelike and point into the same half of the cone at the break points. $|\cdot|$ is the Euclidean norm of coordinate vectors. The curvature is $R(X,Y)Z=\nabla_X\nabla_YZ-\nabla_Y\nabla_XZ-\nabla_{[X,Y]}Z$. In the evolution equations a dot denotes $\dd/\dd\tau$ for the time $\tau$ of \eqref{eq:tau}, a prime $\dd/\dd t$. In Sections~\ref{sec:local} to~\ref{sec:kasner} dots and primes refer to the indicated curve parameters. Notation for the local comparison in Sections~\ref{sec:local}--\ref{sec:hessian} is independent of the evolution system. In those sections $B,C$ are balls, $Q$ is a point, $\gamma$ is a geodesic and $w$ in a coordinate pair is a spatial displacement. The frame, velocity and screen notation is introduced afresh in Section~\ref{sec:kasner}. References by number to works with arXiv versions use the arXiv numbering.

\section{Bianchi class A spacetimes near a Kasner limit point}\label{sec:bianchi}

\subsection{Equations}

Let $g$ be a metric of the form \eqref{eq:metric}. In the orthonormal frame $E_0=\partial_t$, $E_i=e_i/a_i$ the brackets are $[E_0,E_i]=-H_iE_i$ and $[E_j,E_k]=b_iE_i$ for cyclic $(i,j,k)$, where
\[
b_i=\frac{\nu_i\,a_i}{a_ja_k},\qquad b_i'=(2H_i-\theta)\,b_i .
\]
The Koszul formula gives the Ricci tensor of the slices, which is diagonal in this frame with entries
\[
r_i=\tfrac12\bigl[b_i^2-(b_j-b_k)^2\bigr],\qquad R=\sum_ir_i=-\tfrac12\sum_ib_i^2+\sum_{i<j}b_ib_j ,
\]
and the Ricci tensor of $g$: it is diagonal with
\[
\Ric_{00}=-\theta'-\sum_iH_i^2,\qquad\Ric_{ii}=H_i'+\theta H_i+r_i .
\]
These are the equations of Ellis and MacCallum in the form used in \cite{WH,R00}. For the fluid of Theorem~\ref{thm:X}(b), $\Ric=T-\frac12(\tr T)g$ has the entries $d\rho$ and $e\rho$ with $d=(3\gamma-2)/2$ and $e=(2-\gamma)/2$, and the $00$-component of Einstein's equations is $\theta^2-\sum_iH_i^2+R=2\rho$. So the field equations are
\begin{equation}\label{eq:field}
\theta'=-\sum_iH_i^2-d\rho,\qquad H_i'=-\theta H_i-r_i+e\rho,\qquad\sum_iH_i^2=\theta^2+R-2\rho ,
\end{equation}
and they imply $\rho'=-\gamma\theta\rho$. In vacuum take $\rho=0$ and fix any admissible $\gamma$, say $\gamma=1$.

On an interval on which $\theta>0$ we use, besides \eqref{eq:norm},
\begin{equation}\label{eq:tau}
x_i=\frac{b_i}{\theta}=\nu_in_i,\qquad w=\frac{\rho}{\theta^2},\qquad\frac{\dd\tau}{\dd t}=\theta ,
\end{equation}
and the polynomials $Q=\sum_i\pi_i^2$, $B=Q+d\,w$, $C_i(x)=\frac12[x_i^2-(x_j-x_k)^2]$, $C=\sum_iC_i$. Dividing \eqref{eq:field} by powers of $\theta$ gives an autonomous polynomial system for $y=(\pi,x,w)\in\R^7$:
\begin{equation}\label{eq:system}
\dot\pi_i=(B-1)\pi_i-C_i(x)+e\,w,\qquad\dot x_i=(2\pi_i-1+B)\,x_i,\qquad\dot w=(2B-\gamma)\,w ,
\end{equation}
together with
\begin{equation}\label{eq:aux}
(\log\theta)^{\textstyle\cdot}=-B,\qquad(\log a_i)^{\textstyle\cdot}=\pi_i,\qquad\sum_i\pi_i=1,\qquad Q=1+C(x)-2w .
\end{equation}

\begin{lemma}\label{lem:algebra}
At a Kasner limit point $p$ (with $w(t_m)\to0$ in the fluid case), $\sum_ip_i=\sum_ip_i^2=1$. If a triple with these two properties has two equal entries, it is a permutation of $(1,0,0)$ or of $(-\frac13,\frac23,\frac23)$. If its entries are pairwise distinct, then after reordering
\begin{equation}\label{eq:order}
p_1<0<p_2<p_3<1 .
\end{equation}
\end{lemma}

\begin{proof}
The first claim is \eqref{eq:aux} in the limit, since $C(x(t_m))\to0$. If two entries equal $z$, then $2z^2+(1-2z)^2=1$, so $z=0$ or $z=\frac23$. Let the entries be distinct. From the two sums, $\sum_{i<j}p_ip_j=0$. If one entry were $0$, the product of the other two would vanish and $0$ would occur twice. So no entry is $0$, not all three are positive, and two negative entries would force the third to exceed $1$, against $\sum p_i^2=1$. Hence exactly one entry is negative, and the two positive ones are less than $1$ because the squares add up to $1$.
\end{proof}

\subsection{The solution around the times \texorpdfstring{$t_m$}{t\_m}}

Throughout the rest of this section $(M,g)$ belongs to $\cX$ or its fluid variant in Theorem~\ref{thm:X}(b). The conclusions $\tm>-\infty$ and $\tau\to-\infty$ in Lemma~\ref{lem:centered}(a) use only those hypotheses. For statements involving a sequence take a Kasner limit point $p$ along $t_m\downarrow\tm$ (with $w(t_m)\to0$). We fix a time $t_0$ with $\theta>0$ on $(\tm,t_0]$, normalise $\tau(t_0)=0$, and write
\[
\tau_m=\tau(t_m),\qquad s_m=\frac1{\theta(t_m)},\qquad u=1+\frac{t-t_m}{s_m} .
\]

\begin{lemma}\label{lem:centered}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\tm>-\infty$, $\tau(t)\to-\infty$ as $t\downarrow\tm$, and $s_m\to0$.
\item For every $J>0$ and every $k\ge0$: for all large $m$ the interval $[\tau_m-J,\tau_m+J]$ lies in the range of $\tau$, and $y(\tau_m+v)\to(p,0,0)$ in $C^k([-J,J])$.
\item For every compact $K\subset(0,\infty)$ and every $k\ge0$: for all large $m$ the times $t_m+s_m(u-1)$, $u\in K$, lie in $(\tm,t_0)$, and
\[
s_m\,\theta\longrightarrow\frac1u,\qquad L_{im}(u):=\frac{a_i\bigl(t_m+s_m(u-1)\bigr)}{a_i(t_m)}\longrightarrow u^{p_i}\qquad\text{in }C^k(K).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:field}, $(1/\theta)'=B\ge Q\ge\frac13$ on $(\tm,t_0]$, because $\sum\pi_i=1$. So $0<1/\theta(t)\le1/\theta(t_0)-(t_0-t)/3$ there, which bounds $t_0-\tm$. Also $s_m\to0$ by the definition of $\cX$.

Suppose that $\tau$ were bounded below on $(\tm,t_0]$, by $-T$. By \eqref{eq:system}, $(\log|x_i|)^{\textstyle\cdot}=2\pi_i-1+B\ge\pi_i^2+2\pi_i-1\ge-2$ where $x_i\ne0$, so $|x_i|\le|x_i(t_0)|\,e^{2T}$ on $(\tm,t_0]$. Then $C(x)$ is bounded, and by \eqref{eq:aux} so are $Q\le1+C$, $w\le\frac12(1+C)$ and $B$. But $(\log\theta)^{\textstyle\cdot}=-B$ on a bounded $\tau$-interval then bounds $\theta$, against $\theta\to\infty$. Hence $\tau\to-\infty$.

(b) The point $y_*=(p,0,0)$ is an equilibrium of \eqref{eq:system}: $x=0$ and $w=0$ give $C_i=0$ and $B=Q=1$. Let $F$ be the right-hand side, let $L$ be the supremum of $\|DF\|$ on the ball of radius $1$ about $y_*$, and $\epsilon_m=|y(\tau_m)-y_*|\to0$. As long as the solution exists and stays in this ball,
\begin{equation}\label{eq:gron}
|y(\tau_m+v)-y_*|\le\epsilon_m\,e^{L|v|} ,
\end{equation}
by Gr\"onwall's inequality applied to $|y-y_*|\le\epsilon_m+L\int|y-y_*|$. Given $J$, for large $m$ we have $\tau_m+J<0$ and $\epsilon_me^{LJ}<1$; the solution exists on $[\tau_m-J,\tau_m+J]\subset(-\infty,0]$ and \eqref{eq:gron} holds there. The derivatives are $y^{(k)}=F_k(y)$ with polynomials $F_1=F$, $F_{k+1}=DF_k\cdot F$, all of which vanish at $y_*$.

(c) Write $v=\tau-\tau_m$. By \eqref{eq:aux} and (b), $\frac{\dd}{\dd v}\log(s_m\theta)=-B\to-1$ and $\frac{\dd}{\dd v}\log(a_i/a_i(t_m))=\pi_i\to p_i$ uniformly on $[-J,J]$ with all derivatives, and both logarithms vanish at $v=0$. So $s_m\theta\to e^{-v}$ and $a_i/a_i(t_m)\to e^{p_iv}$. Further $\dd u/\dd v=1/(s_m\theta)\to e^v$ and $u(0)=1$, so $u\to e^v$ in $C^k([-J,J])$. Choose $J$ with $K\subset(e^{-J},e^J)$. For large $m$ the function $v\mapsto u$ is a diffeomorphism of $[-J,J]$ onto an interval containing $K$, and its inverse converges to $\log u$ in $C^k(K)$. Composition gives (c); the times lie in $(\tm,t_0)$ because the corresponding values of $\tau$ lie in $[\tau_m-J,\tau_m+J]\subset(-\infty,0)$.
\end{proof}

\begin{lemma}\label{lem:growth}
If $\max_ip_i<1$, then $a_i(t_m)/s_m\to\infty$ for $i=1,2,3$.
\end{lemma}

\begin{proof}
For types VIII and IX all $|\nu_i|=1$, and by \eqref{eq:norm}, $(s_m/a_i(t_m))^2=n_j(t_m)\,n_k(t_m)\to0$.

For the other types we are in vacuum, and there is an index $\ell$ with $\nu_\ell=0$. Then $b_\ell=0$, $r_j+r_k=0$ and $R=r_\ell=-\frac12(b_j-b_k)^2\le0$, so $Q=1+C\le1$ and $|\pi_i|\le1$ on $(\tm,t_0]$. By \eqref{eq:field},
\[
(\theta-H_\ell)'=-\sum_iH_i^2+\theta H_\ell+r_\ell=-\theta\,(\theta-H_\ell).
\]
So $\theta-H_\ell=\theta(1-\pi_\ell)$ has a fixed sign on $(\tm,t_0]$, and the sign is positive because $\pi_\ell(t_m)\to p_\ell<1$. For each $i$ put $P_i=a_i(\theta-H_\ell)>0$. Then
\[
(\log P_i)^{\textstyle\cdot}=\pi_i-1\le0,\qquad P_i=a_i\theta\,(1-\pi_\ell)\le2a_i\theta .
\]
Let $\delta=\frac12(1-\max_ip_i)$ and $J>0$. For large $m$, $\tau_m+J<0$ and $\pi_i-1\le-\delta$ on $[\tau_m,\tau_m+J]$ by Lemma~\ref{lem:centered}(b). Since $P_i$ is non-increasing in $\tau$,
\[
\frac{2a_i(t_m)}{s_m}\ \ge\ P_i(\tau_m)\ \ge\ e^{\delta J}P_i(\tau_m+J)\ \ge\ e^{\delta J}P_i(0).
\]
As $J$ is arbitrary, $a_i(t_m)/s_m\to\infty$.
\end{proof}

Between the times $t_m$ the solution may be far from every Kasner solution; only the monotonicity of $P_i$ is used there.

\subsection{Charts}

Identify the Lie algebra of $G$ with $\R^3$ by the basis $(e_i)$, and let $\xi=(\xi^1,\xi^2,\xi^3)$, an $\R^3$-valued one-form on $N$. For $q=\Gamma h\in N$ and $Y\in\R^3$ write $q\exp(Y)=\Gamma h\exp_G(Y)$. Put
\begin{gather*}
D_m=\diag\Bigl(\frac{s_m}{a_1(t_m)},\frac{s_m}{a_2(t_m)},\frac{s_m}{a_3(t_m)}\Bigr),\qquad\varphi_{m,q}(X)=q\exp(D_mX),\\
\Phi_{m,q}(u,X)=\bigl(t_m+s_m(u-1),\ \varphi_{m,q}(X)\bigr).
\end{gather*}

\begin{proposition}\label{prop:charts}
Assume $\max_ip_i<1$. Let $\cD\subset(0,\infty)\times\R^3$ be open with compact closure in $(0,\infty)\times\R^3$. For all large $m$ and all $q\in N$ the map $\Phi_{m,q}$ is a smooth embedding of $\cD$ into $M$, and
\[
s_m^{-2}\,\Phi_{m,q}^*\,g\ \longrightarrow\ g_p:=-\dd u^2+\sum_{i=1}^3u^{2p_i}\,(\dd X^i)^2\qquad\text{in }C^k(\cD)\text{ for every }k,
\]
uniformly in $q\in N$.
\end{proposition}

\begin{proof}
\emph{Injectivity.} The map $(q,Y)\mapsto(q,q\exp(Y))$ from $N\times\R^3$ to $N\times N$ has an invertible differential at the points $(q,0)$, because $\frac{\dd}{\dd r}q\exp(rY)|_{r=0}=\sum Y^ie_i(q)$. By the inverse function theorem every $q_0$ has a neighbourhood $V$ and a number $\epsilon(q_0)>0$ such that this map is a diffeomorphism of $V\times\{|Y|<\epsilon(q_0)\}$ onto its image. As $N$ is compact there is one $\epsilon>0$ such that $Y\mapsto q\exp(Y)$ is an embedding of $\{|Y|<\epsilon\}$ for every $q\in N$. By Lemma~\ref{lem:growth}, $\|D_m\|\to0$, so for large $m$ the map $\varphi_{m,q}$ is an embedding of any given ball, and $\Phi_{m,q}$ is an embedding of $\cD$ by Lemma~\ref{lem:centered}(c).

\emph{The coframe.} The form $\xi$ is the Maurer--Cartan form of $G$, and the differential of the exponential map is $\xi\bigl(\dd\exp_Y(W)\bigr)=\int_0^1\exp(-r\ad_Y)W\,\dd r$. Hence $\omega_m:=D_m^{-1}\varphi_{m,q}^*\xi$ is, at the point $X$,
\[
\omega_m(X)\,W=\int_0^1\exp\bigl(-r\ad^{(m)}_X\bigr)W\,\dd r,\qquad\ad^{(m)}_XW=D_m^{-1}\bigl[D_mX,D_mW\bigr].
\]
It does not depend on $q$. The bracket $D_m^{-1}[D_m\,\cdot\,,D_m\,\cdot\,]$ has the form \eqref{eq:brackets} with $\nu_i$ replaced by
\[
\nu_i\,\frac{(D_m)_{jj}(D_m)_{kk}}{(D_m)_{ii}}=\frac{\nu_i\,a_i(t_m)}{a_j(t_m)a_k(t_m)\,\theta(t_m)}=x_i(t_m)\longrightarrow0 .
\]
So $\ad^{(m)}_X\to0$ and $\omega_m(X)W\to W$ with all derivatives in $X$, uniformly on compact sets: the components $\omega^i_m$ converge to $\dd X^i$.

\emph{The metric.} By \eqref{eq:metric}, $s_m^{-2}\Phi_{m,q}^*g=-\dd u^2+\sum_iL_{im}(u)^2\,(\omega^i_m)^2$ with the functions $L_{im}$ of Lemma~\ref{lem:centered}(c), which converge to $u^{p_i}$.
\end{proof}

\section{Local geometry of converging metrics}\label{sec:local}

In this section and the next two we prove Theorem~\ref{thm:O}. Let $U$, $g_m$, $g_\infty$ be as there. The index $m$ runs through the large integers and $\infty$.

\begin{lemma}\label{lem:local}
There are $m_0$, constants $C_0\ge1$ and $\delta>0$, and open coordinate balls $B\subset C$ about $o$, with $\overline B\subset C$ and $\overline C\subset U$ compact, such that for $m\ge m_0$ and for $m=\infty$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item On $\overline C$, every future directed causal vector $V$ of $g_m$ satisfies
\begin{equation}\label{eq:cone}
|V|\le C_0\,\dd u(V),\qquad\sqrt{-g_m(V,V)}\le C_0\,\dd u(V).
\end{equation}
\item For $x,y\in\overline B$ there is exactly one vector $v=L_m(x,y)$ with $|v|<\delta$ and $\exp^m_x(v)=y$. It satisfies $|v|\le2|x-y|$, the geodesic $c_{xy}(q)=\exp^m_x(qv)$, $0\le q\le1$, lies in $C$, and $L_m(y,x)=-\dot c_{xy}(1)$. The maps $L_m$, and the maps $(x,y,q)\mapsto(c_{xy}(q),\dot c_{xy}(q))$, converge to those of $g_\infty$ in $C^1$.
\item The function $F_m(x,y)=-g_m\bigl(L_m(x,y),L_m(x,y)\bigr)$ on $\overline B\times\overline B$ is symmetric, its differential in a direction $(U_0,U_1)$ is
\begin{equation}\label{eq:firstvar}
\dd F_m(U_0,U_1)=2\,g_m\bigl(\dot c_{xy}(0),U_0\bigr)-2\,g_m\bigl(\dot c_{xy}(1),U_1\bigr),
\end{equation}
and $F_m\to F_\infty$ in $C^2(\overline B\times\overline B)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\dd u$ is timelike for $g_\infty$ at $o$, hence for $g_m$ on a small closed ball $\overline C$ and all large $m$. So $\dd u(V)\neq0$ for causal $V\ne0$ there; the sign on the future cone is constant on $\overline C$, and it is positive at $o$. The set of pairs (point of $\overline C$, future causal vector with $|V|=1$), for all these metrics, is compact, and $\dd u$ has a positive lower bound on it. The metric coefficients are bounded.

(b) The geodesic equation of $g_m$ is $X'=V$, $V'=-\Gamma_m(X)(V,V)$, and the Christoffel symbols converge in $C^1$ on $\overline C$. For $x$ in the ball of half the radius and $|v|\le\delta$, with $\delta$ small, the solution exists on $[0,1]$, stays in $C$, has $|V|\le2|v|$, and depends on $(x,v)$ in a $C^1$ way, with $C^1$ convergence as $m\to\infty$; this is continuous dependence for ordinary differential equations and for their first variation. At $v=0$ the derivative of $v\mapsto X(1;x,v)$ is the identity, so for small $\delta$ it differs from the identity by less than $\frac12$, uniformly. For $|x-y|<\delta/4$ the map $v\mapsto v+y-X(1;x,v)$ is then a contraction of the closed $\delta$-ball, and its fixed point is $L_m(x,y)$, with $|L_m(x,y)|\le2|x-y|$. Uniform contraction gives convergence of the fixed points, and the implicit function theorem gives $C^1$ convergence. Choose $B$ of radius less than $\delta/16$. Then the reversed geodesic has initial velocity $-\dot c_{xy}(1)$ of norm less than $\delta$, so it is the selected one.

(c) Symmetry follows from (b). $F_m(x,y)$ is minus the energy $\int_0^1g_m(\dot c,\dot c)\,\dd q$ of $c=c_{xy}$. For a variation of the endpoints, the first variation formula (differentiate under the integral, commute the two derivatives, integrate by parts, use the geodesic equation) gives \eqref{eq:firstvar}. The right-hand side of \eqref{eq:firstvar} converges in $C^1$ by (b). So $F_m$ converges in $C^2$.
\end{proof}

We fix $\lambda>0$ so small that $8C_0\lambda<\delta$ and that the closed ball $K$ of radius $C_0\lambda$ about $o$ lies in the ball of a quarter of the radius of $B$. By \eqref{eq:cone}, every future directed timelike path in $C$ that starts at $o$ stays in $K$ as long as $u\le1+\lambda$.

\begin{lemma}\label{lem:radial}
Let $c:[0,1]\to B$ be a future directed timelike path of $g_m$ from $x$ to $y\ne x$. Then $L_m(x,y)$ is future directed timelike, and the $g_m$-length of $c$ is at most $\sqrt{F_m(x,y)}$, the length of the geodesic $c_{xy}$. If moreover $x=o$ and $u(y)\le1+\lambda$, then the paths $c^\vartheta$, $0\le\vartheta\le1$, that follow the geodesic from $o$ to $c(\vartheta)$ and then $c$, are future directed timelike paths in $K$ from $o$ to $y$, they depend continuously on $\vartheta$, and $c^0=c$, $c^1=c_{oy}$.
\end{lemma}

\begin{proof}
Write $\phi(\sigma)=F_m(x,c(\sigma))$ and $Y=c'(\sigma)$. Near $\sigma=0$, $L_m(x,c(\sigma))=\sigma\,c'(0)+o(\sigma)$ is future directed timelike. Suppose there is a first $\sigma>0$ at which $L_m(x,c(\sigma))$ is not timelike. There it is future directed null and not zero, since $u$ increases along $c$. By \eqref{eq:firstvar}, the left derivative is $\phi'(\sigma)=-2g_m(\dot c_{x c(\sigma)}(1),Y)>0$, because the product of a future null and a future timelike vector is negative. But $\phi>0$ before $\sigma$ and $\phi(\sigma)=0$. So there is no such $\sigma$. Where $\phi>0$, \eqref{eq:firstvar} and the reversed Cauchy--Schwarz inequality give
\[
\frac{\dd}{\dd\sigma}\sqrt{\phi}=-g_m\Bigl(\frac{\dot c_{xc(\sigma)}(1)}{\sqrt{\phi}},Y\Bigr)\ \ge\ \sqrt{-g_m(Y,Y)} ,
\]
and integration gives the bound on the length. For $\vartheta>0$ take $c^\vartheta(s)=c_{o c(\vartheta)}(s/\vartheta)$ for $0\le s\le\vartheta$, followed by $c(s)$ for $s\ge\vartheta$, omitting the tail at $\vartheta=1$. Put $c^0=c$. All the paths $c^\vartheta$ are future directed timelike and start at $o$ with $u\le1+\lambda$, so they lie in $K$; continuity in $\vartheta$, also at $\vartheta=0$, follows from $|L_m(o,c(\vartheta))|\le2|c(\vartheta)-o|$ and Lemma~\ref{lem:local}(b).
\end{proof}

\section{Comparison with the extension}\label{sec:compare}

Let $\iota:M\to\Mt$ and the continuation $\sigma$ of $\iota\circ\beta$ to $[0,b]$ be as in Theorem~\ref{thm:O}. Near $\sigma(0)$ we use a chart $\psi=(x^0,x')$ of $\Mt$, centred at $\sigma(0)$, in which $\gt=\eta=\diag(-1,1,\dots,1)$ at the origin and in which $\sigma$ is a piece of the positive $x^0$-axis. In any initial chart extend the coordinate curve $\sigma$ smoothly to small negative parameters, using smoothness up to the endpoint. Use the local diffeomorphism $(x^0,x')\mapsto\sigma(cx^0)+\sum_ix'^iV_i$ with suitable constant vectors $V_i$ and $c>0$. Let $Z$ be an open cylinder about the origin of this chart on which the operator norm of $\gt-\eta$ is less than $\frac14$. Then every timelike vector $(h,w)$ at a point of $Z$ has $|w|<2|h|$; we call it \emph{chart-future} if $h>0$. We shorten $\beta$ so that $\sigma$ lies in $Z$, and write
\[
\Psi_m=\iota\circ\Phi_m:U\to\Mt,\qquad\Psi_m^*\,\gt=s_m^2\,g_m .
\]
$\Psi_m$ is a smooth embedding. A path in $U$ is timelike for $g_m$ exactly if its image is timelike for $\gt$, and the $\gt$-length of the image is $s_m$ times the $g_m$-length.

\begin{lemma}\label{lem:tips}
For all large $m$ the curve $\Phi_m^{-1}\circ\beta$, which starts at $o$ at the parameter $z_m$, stays in $K$ until it reaches a point $Q_m$ with $u(Q_m)=1+\lambda$, at a parameter $z_m'$, and $z_m'\to0$.
\end{lemma}

\begin{proof}
As long as $\beta$ stays in $\Phi_m(C)$, the curve $\Phi_m^{-1}\circ\beta$ is future directed timelike for $g_m$; so $u$ increases along it, and it stays in the compact set $K\subset C$ while $u\le1+\lambda$. Hence it cannot leave $C$ before $u$ reaches $1+\lambda$, and either it reaches $u=1+\lambda$ at some parameter $z_m'$, or it stays in $K$ with $u<1+\lambda$ up to the parameter $b$; in the second case put $z_m'=b$. By \eqref{eq:cone} the $g_m$-length of the piece between $z_m$ and $z_m'$ is at most $C_0\lambda$, so the $g$-length of $\beta|_{[z_m,z_m']}$ is at most $s_mC_0\lambda\to0$. Since every piece $\beta|_{[z,z']}$ with $0<z<z'$ has positive length and $z_m\to0$, this forces $z_m'\to0$. In particular $z_m'<b$ for large $m$, and the first case holds.
\end{proof}

Let $a_m<b_m$ be the values of $x^0$ at $\Psi_m(o)=\sigma(z_m)$ and at $\Psi_m(Q_m)=\sigma(z_m')$, and
\[
\Delta_m=b_m-a_m>0,\qquad\gamma_m=c_{oQ_m},\qquad\ell_m=\sqrt{F_m(o,Q_m)} .
\]
So $a_m,b_m,\Delta_m\to0$, and $\ell_m$ is the $g_m$-length of the geodesic $\gamma_m$ from $o$ to $Q_m$; it is positive by Lemma~\ref{lem:radial}, and $\ell_m\le C_0\lambda$ by \eqref{eq:cone}. It may tend to $0$. Let $\mathrm{Box}_m=\{a_m\le x^0\le b_m,\ |x'|\le2\Delta_m\}$, a compact subset of $Z$ for large $m$.

\begin{lemma}[Confinement]\label{lem:confine}
Let $m$ be large and let $c$ be a future directed timelike path of $g_m$ in $C$ from $o$ to $Q_m$. Then $c$ lies in $K$, and $\Psi_m\circ c$ is a chart-future timelike path in $\mathrm{Box}_m$.
\end{lemma}

\begin{proof}
$c$ lies in $K$ because $u\le1+\lambda$ along it. By Lemma~\ref{lem:radial}, applied to $c$ and to the lifted piece $\Phi_m^{-1}\circ\beta|_{[z_m,z_m']}$ of the witness, there is a continuous family $c^\vartheta$, $\vartheta\in[0,2]$, of future directed timelike paths in $K$ from $o$ to $Q_m$ that starts with the piece of the witness, passes through $\gamma_m$ and ends with $c$. Let $I$ be the set of $\vartheta$ with $\Psi_m\circ c^\vartheta\subset Z$. It contains $0$, and it is open because the paths are compact and $Z$ is open.

Let $\vartheta\in I$. The path $\Psi_m\circ c^\vartheta$ is timelike for $\gt$ and lies in $Z$, where the chart-future vectors form one of the two halves of the cone, continuously. The images of the future directed vectors of $g_m$ give a continuous choice of a half cone along the path. The two choices agree at the starting point $\sigma(z_m)$, because the tangent of the witness is future directed in $M$ and chart-future. So they agree along the path, and $\Psi_m\circ c^\vartheta$ is chart-future. Then $x^0$ increases along it from $a_m$ to $b_m$ and $|\dd x'/\dd x^0|<2$, so it lies in $\mathrm{Box}_m$. This set is compact, so $I$ is closed. Hence $I=[0,2]$.
\end{proof}

On $\Psi_m^{-1}(Z)$ we use the normalised coordinates
\[
Z_m=\frac{\psi\circ\Psi_m-(a_m,0)}{\Delta_m},
\]
in which $o$ and $Q_m$ are the points $0$ and $\mathsf T=(1,0)$. Let $\delta_m$ be the supremum of the operator norm of $\gt-\eta$ over $\mathrm{Box}_m$. Then $\delta_m\to0$, because $\gt$ is continuous and equals $\eta$ at the origin. With $l_m=\sqrt{(1+\delta_m)/(1-\delta_m)}\to1$, every vector $V=(h,w)$ at a point of $\mathrm{Box}_m$ satisfies
\begin{equation}\label{eq:sandwich}
(1-\delta_m)\bigl(h^2-l_m^2|w|^2\bigr)\ \le\ -\gt(V,V)\ \le\ (1+\delta_m)\bigl(h^2-|w|^2/l_m^2\bigr).
\end{equation}

\begin{lemma}\label{lem:lengths}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Let a nonconstant chart-future timelike path in $\mathrm{Box}_m$ have the displacement $(h,w)$ in the normalised coordinates. Then $h>|w|/l_m$, and its $\gt$-length is at most $\Delta_m\sqrt{1+\delta_m}\,\sqrt{h^2-|w|^2/l_m^2}$.
\item A straight segment in $\mathrm{Box}_m$ with normalised displacement $(h,w)$, $h>l_m|w|$, is chart-future timelike and has $\gt$-length at least $\Delta_m\sqrt{1-\delta_m}\,\sqrt{h^2-l_m^2|w|^2}$.
\item $\displaystyle\sqrt{1-\delta_m}\ \le\ \frac{s_m\,\ell_m}{\Delta_m}\ \le\ \sqrt{1+\delta_m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Parametrise the path by the normalised time, with velocity $(1,\nu)$. By \eqref{eq:sandwich}, $|\nu|<l_m$, so $|w|\le\int_0^h|\nu|\,\dd s<l_m h$. The length is at most $\Delta_m\sqrt{1+\delta_m}\int_0^h\sqrt{1-|\nu|^2/l_m^2}$. The function $\nu\mapsto\sqrt{1-|\nu|^2/l_m^2}$ is concave, so the integral is at most $h$ times its value at the mean velocity $w/h$. (b) is \eqref{eq:sandwich}. (c) The upper bound is (a) for $\Psi_m\circ\gamma_m$, which lies in $\mathrm{Box}_m$ by Lemma~\ref{lem:confine}, has displacement $(1,0)$ and $\gt$-length $s_m\ell_m$. For the lower bound, the piece of the witness between the two tips is a straight segment with displacement $(1,0)$, of $\gt$-length at least $\Delta_m\sqrt{1-\delta_m}$ by (b); its lift is a future directed timelike path in $K$ from $o$ to $Q_m$, of $g_m$-length at most $\ell_m$ by Lemma~\ref{lem:radial}.
\end{proof}

\begin{lemma}[Reverse lift]\label{lem:reverse}
Let $m$ be large, and let $P$ be a piecewise linear path from $0$ to $\mathsf T$ in the normalised coordinates, each piece of which has a displacement $(h,w)$ with $h>l_m|w|$. Then $P$ is the image under $Z_m$ of a future directed timelike path of $g_m$ in $K$ from $o$ to $Q_m$.
\end{lemma}

\begin{proof}
For $r\in[0,1]$ let $P_r$ be the path with the same time components and with the spatial components multiplied by $r$. Its pieces satisfy the same inequalities. The normalised time runs from $0$ to $1$ and the spatial speed is less than $1/l_m$, so the path stays in the normalised box. Thus by \eqref{eq:sandwich} it corresponds to a chart-future timelike path $\hat P_r$ in $\mathrm{Box}_m$ from $\sigma(z_m)$ to $\sigma(z_m')$. Let $I$ be the set of $r$ with $\hat P_r\subset\Psi_m(C)$. It is open, since $\Psi_m(C)$ is open in $\Mt$, and it contains $0$, since $\hat P_0$ is the piece of the witness. Let $r\in I$. As $\Psi_m$ is injective, $\Psi_m^{-1}\circ\hat P_r$ is a path in $C$ from $o$ to $Q_m$; it is timelike for $g_m$, and future directed by the argument with the two choices of half cones in the proof of Lemma~\ref{lem:confine}. So it lies in $K$, and $\hat P_r\subset\Psi_m(K)$, a compact set. Hence $I$ is closed, and $I=[0,1]$.
\end{proof}

The \emph{flat diamond} is $\mathsf D=\{(h,w)\in\R^{1+n}:\ |w|<\min(h,1-h)\}$. For $c>0$ we call a point $P\in B$ \emph{$c$-interior} (for the index $m$) if $L_m(o,P)$ and $L_m(P,Q_m)$ are future directed timelike and $F_m(o,P)\ge c^2\ell_m^2$, $F_m(P,Q_m)\ge c^2\ell_m^2$. Such a point lies in $K$: the geodesics from $o$ to $P$ and from $P$ to $Q_m$ are future directed timelike, so $u(P)<1+\lambda$.

\begin{proposition}\label{prop:flat}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $P_m$ is $c$-interior for all large $m$, with a fixed $c>0$, then every limit point of $Z_m(P_m)$ lies in $\mathsf D$.
\item $Z_m(\gamma_m(v))\to(v,0)$ for every $v\in(0,1)$.
\item Let $P_m$ and $R_m$ be $c$-interior for all large $m$, with a fixed $c>0$, let $L_m(P_m,R_m)$ be future directed timelike, and let $Z_m(P_m)\to P$ and $Z_m(R_m)\to R$. Then
\begin{equation}\label{eq:flat}
\frac{F_m(P_m,R_m)}{\ell_m^2}\ \longrightarrow\ -\eta(R-P,R-P).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The two geodesics from $o$ to $P_m$ and from $P_m$ to $Q_m$ form a future directed timelike path in $C$. By Lemma~\ref{lem:confine} and Lemma~\ref{lem:lengths}(a), with $(h,w)=Z_m(P_m)$,
\[
c\,s_m\ell_m\le\Delta_m\sqrt{1+\delta_m}\,\sqrt{h^2-|w|^2/l_m^2},\qquad c\,s_m\ell_m\le\Delta_m\sqrt{1+\delta_m}\,\sqrt{(1-h)^2-|w|^2/l_m^2},
\]
and $0\le h\le1$. By Lemma~\ref{lem:lengths}(c), a limit point $(h,w)$ satisfies $c\le\sqrt{h^2-|w|^2}$ and $c\le\sqrt{(1-h)^2-|w|^2}$.

(b) By the velocity estimate in the proof of Lemma~\ref{lem:local}(b),
\[
|\dot\gamma_m|\le 2|L_m(o,Q_m)|\le4C_0\lambda<\delta .
\]
Thus each affine subsegment, also in reverse, is the selected short geodesic by uniqueness. The point $\gamma_m(v)$ is $c$-interior with $c=\min(v,1-v)$, and $F_m(o,\gamma_m(v))=v^2\ell_m^2$, $F_m(\gamma_m(v),Q_m)=(1-v)^2\ell_m^2$. As in (a), a limit point satisfies $v\le\sqrt{h^2-|w|^2}$ and $1-v\le\sqrt{(1-h)^2-|w|^2}$. So $h\ge v$, $1-h\ge1-v$ and $w=0$.

(c) The geodesics $o\to P_m\to R_m\to Q_m$ form a future directed timelike path in $C$. By Lemma~\ref{lem:confine} and Lemma~\ref{lem:lengths}(a), applied to the middle piece, whose $g_m$-length is $\sqrt{F_m(P_m,R_m)}$,
\[
s_m\sqrt{F_m(P_m,R_m)}\le\Delta_m\sqrt{1+\delta_m}\,\sqrt{h_m^2-|w_m|^2/l_m^2},\qquad(h_m,w_m)=Z_m(R_m)-Z_m(P_m).
\]
With Lemma~\ref{lem:lengths}(c) this gives $\limsup F_m(P_m,R_m)/\ell_m^2\le h^2-|w|^2$ and $h\ge|w|$ for $(h,w)=R-P$. If $h=|w|$ we are done. Let $h>|w|$. By (a), $P$ and $R$ lie in $\mathsf D$. So for large $m$ the three straight pieces from $0$ to $Z_m(P_m)$, to $Z_m(R_m)$ and to $\mathsf T$ satisfy the strict inequalities of Lemma~\ref{lem:reverse}. Their lift is a future directed timelike path in $K$ from $o$ to $Q_m$, and it passes through $P_m$ and $R_m$ because $\Psi_m$ is injective. Its middle piece is a future directed timelike path in $B$ from $P_m$ to $R_m$, so by Lemma~\ref{lem:radial} and Lemma~\ref{lem:lengths}(b),
\[
s_m\sqrt{F_m(P_m,R_m)}\ \ge\ \Delta_m\sqrt{1-\delta_m}\,\sqrt{h_m^2-l_m^2|w_m|^2},
\]
and $\liminf F_m(P_m,R_m)/\ell_m^2\ge h^2-|w|^2$ by Lemma~\ref{lem:lengths}(c).
\end{proof}

Thus for the ordered pairs in (c) the normalised squared separation has the flat limit, even when the limiting displacement is null. This local comparison uses the embedding and the timelike witness in a Hausdorff extension. The boundary condition identifies the application. The local estimates themselves only require a smooth timelike continuation at the endpoint in the continuous metric, even if the endpoint lies in the image.

\section{The transverse Hessian}\label{sec:hessian}

Pass to a subsequence along which $Q_m\to Q\in K$. Then $u(Q)=1+\lambda$, and by Lemma~\ref{lem:local}(b) the geodesics $\gamma_m$ converge with their velocities to the geodesic $\gamma=c_{oQ}$ of $g_\infty$. Its velocity $k=\dot\gamma$ does not vanish, and it is future directed causal as a limit of future directed timelike vectors. It may be null; then $\ell_m\to0$.

Fix $a\in(0,1)$ and a vector $e$ at $\gamma(a)$ with $g_\infty(e,e)=1$ and $g_\infty(e,k(a))=0$. There are vectors $e_m\to e$ at $\gamma_m(a)$ with $g_m(e_m,e_m)=1$ and $g_m(e_m,\dot\gamma_m(a))=0$: subtract from $e$ the multiple of a fixed timelike vector $Y$ with coefficient $g_m(e,\dot\gamma_m(a))/g_m(Y,\dot\gamma_m(a))$, which tends to $0$, and normalise. Put
\begin{gather*}
\zeta_m(r)=\exp^m_{\gamma_m(a)}(r\,e_m),\qquad f_m(v,\epsilon)=\frac{F_m\bigl(\gamma_m(v),\zeta_m(\epsilon\,\ell_m)\bigr)}{\ell_m^2},\\
H_m(v)=\frac{\dd^2}{\dd r^2}\Big|_{r=0}F_m\bigl(\gamma_m(v),\zeta_m(r)\bigr),
\end{gather*}
for $0\le v\le1$, and let $H=H_\infty$ be the same second derivative for $g_\infty$, $\gamma$ and $e$.

\begin{lemma}\label{lem:expand}
$H_m\to H$ uniformly on $[0,1]$, and
\begin{equation}\label{eq:expand}
f_m(v,\epsilon)=(a-v)^2+\tfrac12\,\epsilon^2H_m(v)+\epsilon^2E_m(v,\epsilon),\qquad\sup_{m,\,v}|E_m(v,\epsilon)|\longrightarrow0\quad(\epsilon\to0).
\end{equation}
\end{lemma}

\begin{proof}
Let $\phi(r)=F_m(\gamma_m(v),\zeta_m(r))$. Since $\gamma_m$ is an affinely parametrised geodesic with $-g_m(\dot\gamma_m,\dot\gamma_m)=\ell_m^2$, we have $L_m(\gamma_m(v),\gamma_m(a))=(a-v)\dot\gamma_m(v)$ and $\phi(0)=(a-v)^2\ell_m^2$. By \eqref{eq:firstvar}, $\phi'(0)=-2(a-v)\,g_m(\dot\gamma_m(a),e_m)=0$. The curves $\zeta_m$ converge in $C^2$ by the geodesic equation, and $F_m$ converges in $C^2$; so $\phi''$ converges uniformly in $(r,v)$, which gives $H_m\to H$, and $\sup_{m,v}|\phi''(r)-\phi''(0)|\to0$ as $r\to0$. Taylor's formula at $r=\epsilon\ell_m$ and $\ell_m\le C_0\lambda$ give \eqref{eq:expand}.
\end{proof}

\begin{proposition}\label{prop:affine}
The function $H$ is affine on $(0,a)$.
\end{proposition}

\begin{proof}
Fix $0<v-r<v<v+r<a$. For sufficiently small $|\epsilon|$, the points $\zeta_m(\epsilon\ell_m)$ lie in $B$ uniformly for large $m$. Indeed $\gamma_m(a)\in K\subset B$, $K$ is compact, $\ell_m\le C_0\lambda$ and $e_m$ is bounded, so the uniform geodesic velocity estimate in the proof of Lemma~\ref{lem:local} keeps these short transverse segments in $B$. By \eqref{eq:expand}, also used at $v=0$ and at $v=1$ with the symmetry of $F_m$, there is $\epsilon_0>0$ such that for $|\epsilon|\le\epsilon_0$ and all large $m$ the numbers $f_m(b,\epsilon)$, $b\in\{0,v-r,v,v+r\}$, and $F_m(\zeta_m(\epsilon\ell_m),Q_m)/\ell_m^2$ are bounded below by a positive constant. The corresponding vectors $L_m$ are then timelike, and future directed by continuity in $\epsilon$. So the points $\gamma_m(v-r)$, $\gamma_m(v)$, $\gamma_m(v+r)$ and $\zeta_m(\epsilon\ell_m)$ are $c$-interior for some $c>0$, and $L_m(\gamma_m(b),\zeta_m(\epsilon\ell_m))$ is future directed timelike for the three values of $b$.

Fix $\epsilon$ with $0<|\epsilon|\le\epsilon_0$. Every subsequence has a further subsequence along which $Z_m(\zeta_m(\epsilon\ell_m))$ converges, to a point $(h,w)$. By Proposition~\ref{prop:flat}(b),(c), along it $f_m(b,\epsilon)\to(h-b)^2-|w|^2$ for the three values of $b$, so
\[
f_m(v-r,\epsilon)-2f_m(v,\epsilon)+f_m(v+r,\epsilon)\ \longrightarrow\ 2r^2 ,
\]
and this limit does not depend on $(h,w)$, so it holds for the whole sequence. By \eqref{eq:expand} the left-hand side is $2r^2+\frac12\epsilon^2[H_m(v-r)-2H_m(v)+H_m(v+r)]$ up to an error of at most $4\epsilon^2\sup|E_m(\cdot,\epsilon)|$. Letting $m\to\infty$ and then $\epsilon\to0$ gives $H(v-r)-2H(v)+H(v+r)=0$. A continuous function with this property for all such $v,r$ is affine.
\end{proof}

\begin{lemma}\label{lem:jacobi}
As $h\downarrow0$,
\[
H(a-h)=-2+\tfrac23\,h^2\,g_\infty\bigl(R_\infty(e,k(a))k(a),e\bigr)+o(h^2).
\]
\end{lemma}

\begin{proof}
Let $b=a-h$ and let $c_r$ be the geodesic of $g_\infty$ from $\gamma(b)$ to $\zeta_\infty(r)$, parametrised on $[b,a]$; $c_0=\gamma|_{[b,a]}$. By \eqref{eq:firstvar}, $\frac{\dd}{\dd r}F_\infty(\gamma(b),\zeta_\infty(r))=-2h\,g_\infty(\dot c_r(a),\zeta_\infty'(r))$, and since $\zeta_\infty$ is a geodesic,
\[
H(b)=-2h\,g_\infty\bigl(J'(a),e\bigr),
\]
where $J=\partial_rc_r|_{r=0}$ is the Jacobi field along $\gamma$ with $J(b)=0$, $J(a)=e$ and $J''+R_\infty(J,k)k=0$. (For a $C^2$ metric the geodesic flow is $C^1$ and this equation holds.) In a parallel frame along $\gamma$ write $\cA(z)X=R_\infty(X,k(z))k(z)$ and $j(q)=J(b+hq)$. Then $j''=-h^2\cA(b+hq)j$, $j(0)=0$, $j(1)=e$. The Dirichlet inverse of the second derivative on $[0,1]$ has bounded kernel $-\min(q,s)(1-\max(q,s))$. Applied to $j-qe$, it gives $\|j-qe\|_\infty\le C h^2\|j\|_\infty$, since $\cA$ is bounded. Absorbing for small $h$ gives $j(q)=qe+O(h^2)$ uniformly. Integrating $qj''$ gives
\[
h\,J'(a)=j'(1)=e-h^2\int_0^1q\,\cA(b+hq)\,j(q)\,\dd q=e-\tfrac13\,h^2\,\cA(a)e+o(h^2),
\]
using the continuity of the curvature.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:O}]
By Proposition~\ref{prop:affine} and Lemma~\ref{lem:jacobi}, the affine function $H$ has the expansion $-2+\frac23h^2\kappa+o(h^2)$ at $a$, with $\kappa=g_\infty(R_\infty(e,k(a))k(a),e)$. So it is constant and $\kappa=0$. This holds for every $a\in(0,1)$ and every unit spacelike $e\perp k(a)$. If $k(a)$ is timelike, every vector orthogonal to it is a multiple of such an $e$. If $k(a)$ is null, every vector orthogonal to it is a multiple of such an $e$ or a multiple of $k(a)$, and $R_\infty(k,k)=0$. This gives \eqref{eq:O} for $0<a<1$, and at the endpoints by continuity after parallel transport of the test vector.
\end{proof}

\section{Kasner metrics and the proof of the criterion}\label{sec:kasner}

Let $p=(p_1,p_2,p_3)$ satisfy $\sum_ip_i=\sum_ip_i^2=1$ and \eqref{eq:order}, and let
\[
g_p=-\dd u^2+\sum_{i=1}^3u^{2p_i}\,(\dd X^i)^2\qquad\text{on }(0,\infty)\times\R^3,
\]
time-oriented by $\partial_u$. In the orthonormal frame $E_0=\partial_u$, $E_i=u^{-p_i}\partial_{X^i}$ one has $\nabla_{E_0}E_\mu=0$, $\nabla_{E_i}E_0=(p_i/u)E_i$ and $\nabla_{E_i}E_j=\delta_{ij}(p_i/u)E_0$, hence
\begin{equation}\label{eq:curv}
R(E_i,E_0)E_0=\frac{p_i(1-p_i)}{u^2}\,E_i,\qquad R(E_i,E_j)E_l=\frac{p_ip_j}{u^2}\bigl(\delta_{jl}E_i-\delta_{il}E_j\bigr)\quad(i\ne j),
\end{equation}
while $R(E_i,E_j)E_0=0$ and $R(E_i,E_0)E_j$ is a multiple of $E_0$. Let $k=k^0(E_0+\sum_iw_iE_i)$ with $k^0>0$, and let $X=\sum_iX_iE_i$ be spatial. With $J=\diag(p_1,p_2,p_3)$, \eqref{eq:curv} gives
\begin{equation}\label{eq:tidal}
g_p\bigl(R(X,k)k,X\bigr)=\Bigl(\frac{k^0}{u}\Bigr)^2X^\tp B(w)X,\qquad B(w)=J-J^2+(w^\tp Jw)\,J-(Jw)(Jw)^\tp .
\end{equation}
In particular
\begin{equation}\label{eq:B11}
B(w)_{11}=p_1\bigl(1-p_1+p_2w_2^2+p_3w_3^2\bigr)<0\qquad\text{for every }w,
\end{equation}
because $p_1<0$ and $p_2,p_3>0$.

\begin{proposition}\label{prop:kasner}
There is no future directed causal geodesic $\gamma:[0,1]\to(0,\infty)\times\R^3$ of $g_p$, not constant, with $g_p(R(X,\dot\gamma)\dot\gamma,X)=0$ for all $X\perp\dot\gamma$ at every point of $\gamma$.
\end{proposition}

\begin{proof}
Write $k=\dot\gamma=k^0(E_0+w)$. The expression $g_p(R(X,k)k,X)$ does not change if a multiple of $k$ is added to $X$.

\emph{Timelike $k$.} Then every vector is the sum of a vector orthogonal to $k$ and a multiple of $k$, so the hypothesis gives $g_p(R(E_1,k)k,E_1)=0$, against \eqref{eq:tidal} and \eqref{eq:B11}.

\emph{Null $k$.} Then $|w|=1$, a spatial vector $X$ is orthogonal to $k$ exactly if $X\cdot w=0$, and the hypothesis is
\begin{equation}\label{eq:screen}
P\,B(w)\,P=0,\qquad P=I-ww^\tp ,
\end{equation}
along $\gamma$. The geodesic equations of $g_p$ give constants $c_i=u^{2p_i}\,\dd X^i/\dd q$, and the null condition gives
\[
\frac{\dd u}{\dd q}=\sqrt{\cZ(u)},\qquad\cZ(u)=\sum_ic_i^2u^{-2p_i}>0,\qquad w_i=\frac{c_i\,u^{-p_i}}{\sqrt{\cZ(u)}} .
\]
So $u$ increases strictly along $\gamma$, and \eqref{eq:screen} holds with $w=w(u)$ for all $u$ in an interval of positive length. Each entry of $\cZ(u)^3\,P\,B(w(u))\,P$ is a finite sum of terms $c\,u^{\alpha}$ with real $\alpha$, hence a real analytic function of $u\in(0,\infty)$. It vanishes on an interval, hence everywhere. So \eqref{eq:screen} holds for the functions $w(u)$ for all $u>0$.

Let $u\downarrow0$. Let $i_*$ be the index with the largest $p_i$ among those with $c_i\ne0$. Then $w(u)\to\pm E_{i_*}$, and \eqref{eq:screen} passes to the limit. If $i_*\in\{2,3\}$, then $E_1$ is orthogonal to the limit of $w$ and \eqref{eq:screen} gives $B(\pm E_{i_*})_{11}=0$, against \eqref{eq:B11}. If $i_*=1$, then $c_2=c_3=0$, $w=\pm E_1$ for all $u$, and \eqref{eq:screen} says that
\[
B(E_1)_{22}=p_2\,(1+p_1-p_2)\qquad\text{and}\qquad B(E_1)_{33}=p_3\,(1+p_1-p_3)
\]
both vanish. Then $p_2=p_3=1+p_1$, against \eqref{eq:order}.
\end{proof}

\begin{remark}\label{rem:antipode}
For $p=(-\frac13,\frac23,\frac23)$ the last step fails: $1+p_1-p_2=1+p_1-p_3=0$, and the null geodesics along the first axis do satisfy the condition of Theorem~\ref{thm:O}. This is why Theorem~\ref{thm:X} asks for three different exponents, and why Section~\ref{sec:supply} has to produce such a limit point. For $p=(1,0,0)$ the exact metric $g_p$ is flat. In the vacuum Taub--NUT case the exponents $\pi$ tend to this triple after relabelling, but $n\to(0,c,c)$ with $c>0$ by \cite[Proposition~11.1]{R01} and \eqref{eq:dict} below (the other two families in that proposition have positive density). Thus the full state does not have this Kasner limit point in our sense.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:X}]
Let $(M,g)$ be as in (a) or (b), with a Kasner limit point $p$ with three distinct entries along $t_m\downarrow\tm$. By Lemma~\ref{lem:algebra} we may assume \eqref{eq:order}; in particular $\max_ip_i<1$. Suppose that $\iota:M\to\Mt$ is a $C^0$-extension with a past witness $\sigma$, and let $\beta=\iota^{-1}\circ\sigma$ on $(0,1]$.

The function $t$ increases strictly along the future directed timelike curve $\beta$, so $t(\beta(z))$ decreases to a limit $T\ge\tm$ as $z\downarrow0$. If $T>\tm$, then $\beta((0,1])$ lies in the compact set $K'=[T,t(\beta(1))]\times N$. Its image $\iota(K')$ is compact, hence closed in the Hausdorff space $\Mt$, so $\sigma(0)\in\iota(K')\subset\iota(M)$. But $\iota(M)$ is open, because $\iota$ is an immersion between manifolds of the same dimension, and so it contains no point of its boundary. Hence $T=\tm$, and for all large $m$ there is exactly one $z_m$ with $\beta(z_m)=(t_m,q_m)$, and $z_m\downarrow0$.

Let $U=(\frac12,2)\times\{|X|<1\}$ and $\Phi_m=\Phi_{m,q_m}|_U$. By Proposition~\ref{prop:charts}, for large $m$ these are smooth embeddings with $\Phi_m(o)=\beta(z_m)$, and $g_m=s_m^{-2}\Phi_m^*g\to g_p$ in $C^2(U)$. Further $s_m\to0$ by Lemma~\ref{lem:centered}(a), $\dd u$ is timelike for $g_p$, and $\partial_u=s_m\partial_t$ is future directed. So Theorem~\ref{thm:O} applies, with $b=1$ and $g_\infty=g_p$. It gives a future directed causal geodesic of $g_p$ that Proposition~\ref{prop:kasner} excludes.
\end{proof}

\section{Where Kasner limit points with distinct exponents come from}\label{sec:supply}

\subsection{From an antipode to a generic point}

In vacuum, and with the additional density condition in the fluid case, the Kasner limit points of a solution are the points $(p,0,0)$ of the $\alpha$-limit set of the normalised solution $y=(\pi,x,w)$ of \eqref{eq:system}, that is, the limits of $y(\tau_m)$ along sequences $\tau_m\to-\infty$. This set is closed, and it is invariant under the flow of \eqref{eq:system}: if $y(\tau_m)\to z$ and the solution $\zeta$ with $\zeta(0)=z$ exists on an interval containing $0$ and $v$, then $y(\tau_m+v)\to\zeta(v)$ by continuous dependence.

\begin{lemma}[Bridge]\label{lem:bridge}
Consider a solution of \eqref{eq:system}, \eqref{eq:aux} on $(-\infty,0]$ with $w\ge0$ and $x_1x_2x_3\ne0$, such that
\begin{equation}\label{eq:products}
w+|x_1x_2|+|x_1x_3|+|x_2x_3|\longrightarrow0\qquad(\tau\to-\infty).
\end{equation}
If $(p,0,0)$ with $p$ a permutation of $(-\frac13,\frac23,\frac23)$ is in its $\alpha$-limit set, then so is $(p',0,0)$ for a permutation $p'$ of $(-\frac27,\frac37,\frac67)$.
\end{lemma}

\begin{proof}
Let $p=(-\frac13,\frac23,\frac23)$ and $y_*=(p,0,0)$. At $y_*$ we have $B=1$, and the coefficients multiplying $x_1,x_2,x_3,w$ in \eqref{eq:system} are $2p_1=-\frac23$, $\frac43$, $\frac43$ and $2-\gamma$. Fix $c>0$ smaller than $\frac23$ and $2-\gamma$, and a ball $V$ about $y_*$ on whose intersection with the constraint surface and $w\ge0$ we have
\[
2\pi_1-1+B\le-c,\quad 2\pi_i-1+B\ge c\ (i=2,3),\quad 2B-\gamma\ge c,\quad |\dot\pi|\le C_*\bigl(|x|^2+w\bigr).
\]
In particular $\dot w\ge c w$ also when $w=0$. In vacuum we use $\gamma=1$ throughout and the inequality for $w$ is automatic. The last bound holds because $B-1=C(x)+(d-2)w$ by \eqref{eq:aux}. Put $\varsigma=|x_2|+|x_3|+w>0$. Let $y(\tau_l)\to y_*$ with $\tau_l\to-\infty$, let $\epsilon>0$ be small, and follow the solution \emph{forward} from $\tau_l$ until the first time $\sigma_l$ at which $\varsigma=\epsilon$. As long as the solution is in $V$ and $\varsigma\le\epsilon$, we have $\dot\varsigma\ge c\,\varsigma$ and $|x_1|$ decreases, so
\[
\int x_1^2\le\frac{x_1(\tau_l)^2}{2c},\qquad\int\varsigma\le\frac\epsilon c,\qquad\int\varsigma^2\le\frac{\epsilon^2}{2c},\qquad|\pi-\pi(\tau_l)|\le C_*\Bigl(\frac{x_1(\tau_l)^2}{2c}+\frac{\epsilon^2}{2c}+\frac\epsilon c\Bigr),
\]
the integrals being taken from $\tau_l$ to the current time. For small $\epsilon$ and large $l$ these bounds keep the solution inside the ball of half the radius. So it does not leave $V$ before $\varsigma$ reaches $\epsilon$, and $\varsigma$ does reach $\epsilon$ if the solution exists long enough, since $\dot\varsigma\ge c\varsigma$.

We claim that $\sigma_l$ exists and $\sigma_l\to-\infty$. Fix $\tau_*\le0$. If, for infinitely many $l$, the value $\epsilon$ were not reached on $[\tau_l,\tau_*]$, then $|x_1(\tau_*)|\le|x_1(\tau_l)|\,e^{-c(\tau_*-\tau_l)}\to0$ along these $l$, so $x_1(\tau_*)=0$, which is excluded. Hence $\sigma_l\le\tau_*$ for all large $l$.

Pass to a subsequence with $y(\sigma_l)\to z$. Then $z$ is in the $\alpha$-limit set, and at $z$: $x_1=0$, since $|x_1(\sigma_l)|\le|x_1(\tau_l)|\to0$; $w=0$ and $x_2x_3=0$ by \eqref{eq:products}; $|x_2|+|x_3|=\epsilon$; and $|\pi-p|\le C_*(\epsilon^2/2c+\epsilon/c)$. So exactly one of $x_2,x_3$ does not vanish at $z$. Call its index $j$ and the third index $k$.

The set $\{x_1=x_k=0,\ w=0\}$ is invariant under \eqref{eq:system}. On it, and on the constraint \eqref{eq:aux}, $C_j=\frac12x_j^2=-C_1=-C_k$, $B-1=Q-1=-\frac12x_j^2$, and \eqref{eq:system} reduces to
\begin{equation}\label{eq:typeII}
\dot\pi=\tfrac12x_j^2\,(c_*-\pi),\qquad x_j^2=2\,(1-Q),\qquad (c_{*j},c_{*1},c_{*k})=(-1,1,1).
\end{equation}
The solutions are bounded, since $\frac13\le Q\le1$, so the solution $\zeta$ through $z$ exists for all times. Its $\pi$-component moves along the straight line through $\pi(z)$ and $c_*$, towards $c_*$. It converges as $v\to+\infty$, and the limit of $\zeta$ is an equilibrium of \eqref{eq:typeII}. Since $|c_*|^2=3>1\ge Q$, the equilibria are the points with $x_j=0$, that is, $Q=1$. So the limit $p'$ of $\pi(\zeta(v))$ is the point at which the ray from $\pi(z)$ towards $c_*$ meets the Kasner circle $\{\sum\pi_i=1,\ Q=1\}$, and $(p',0,0)$ is in the $\alpha$-limit set, by invariance and closedness.

Use the coordinate order $(j,1,k)$. For the limiting starting point $p=(\frac23,-\frac13,\frac23)$ the points of the ray are $p+r\,(c_*-p)=(\frac23-\frac53r,\ -\frac13+\frac43r,\ \frac23+\frac13r)$, and $Q=1$ means $42r^2-24r=0$. The ray leaves the circle at $r=0$, not tangentially, and meets it again at $r=\frac47$, in the point
\[
(p^\sharp_j,p^\sharp_1,p^\sharp_k)=\bigl(-\tfrac27,\ \tfrac37,\ \tfrac67\bigr).
\]
The second root is simple, since $84(4/7)-24=24$. By the implicit function theorem the second intersection depends smoothly on the starting point near $p$. Hence $|p'-p^\sharp|\le L_*\epsilon$. Take a sequence $\epsilon\downarrow0$ and pass to a subsequence with the same $j\in\{2,3\}$. Closedness of the $\alpha$-limit set gives $(p^\sharp,0,0)$ in it.
\end{proof}

The map $p^\sharp\mapsto p$ along the straight line \eqref{eq:typeII} is the Kasner map of \cite{BKL70}; the lemma follows it backwards for one step.

\subsection{Bianchi IX: Ringstr\"om's theorem}

For IX choose the common sign so that all $\nu_i=1$. Replacing all three spatial frame vectors by their negatives reverses all three structure signs and preserves the metric. The variables of Wainwright and Hsu \cite{WH}, in the normalisation of \cite{R00,R01}, are
\begin{equation}\label{eq:dict}
\Omega=3w,\qquad\Sigma_+=\tfrac12(1-3\pi_1),\qquad\Sigma_-=\tfrac{\sqrt3}2(\pi_2-\pi_3),\qquad N_i=x_i,\qquad\tau_{\mathrm{WH}}=\tfrac13\tau .
\end{equation}
A direct substitution turns \eqref{eq:system}, \eqref{eq:aux} into the equations (2.1)--(2.3) of \cite{R01}; for instance $\Sigma_+^2+\Sigma_-^2=\frac12(3Q-1)$, the constraint becomes $\Omega+\Sigma_+^2+\Sigma_-^2+\frac34[\sum N_i^2-2\sum_{i<j}N_iN_j]=1$, and $3(2\pi_1-1+B)=q-4\Sigma_+$ with $q=\frac12(3\gamma-2)\Omega+2(\Sigma_+^2+\Sigma_-^2)$. The Kasner circle is $\{\Sigma_+^2+\Sigma_-^2=1,\ N=0,\ \Omega=0\}$, and its three \emph{special points} $(\Sigma_+,\Sigma_-)=(-1,0),(\frac12,\pm\frac{\sqrt3}2)$ are the permutations of $p=(1,0,0)$. A solution is \emph{of Taub type} if $N_j=N_k$ and $\pi_j=\pi_k$ for some $j\ne k$ \cite[Definition~3.1]{R01}.

\begin{theorem}[Ringstr\"om {\cite[Theorem~19.2]{R01}}]\label{thm:R}
Let $\frac23<\gamma<2$, and consider a Bianchi IX solution of the equations of Wainwright and Hsu, with $\Omega\ge0$, that is generic in the sense of \cite[Definition~4.3]{R01}. As $\tau\to-\infty$ its distance in $\R^6$ to the closure $\cA$ of the set of vacuum type II points tends to $0$, and it has at least three $\alpha$-limit points on the Kasner circle that are not special.
\end{theorem}

A vacuum solution ($\Omega=0$) is generic exactly if it is not of Taub type, because the other sets excluded in \cite[Definition~4.3]{R01} consist of solutions with $\Omega>0$.

\begin{corollary}\label{cor:IXsupply}
Let $(M,g)$ be of type IX and satisfy the geometric, expansion and field hypotheses of Theorem~\ref{thm:X}\,(a) or (b), without assuming a limit point. Suppose that its normalised solution \eqref{eq:dict} is generic; in vacuum this means that it is not of Taub type. Then $(M,g)$ has a Kasner limit point with three distinct entries, along which $w\to0$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:centered}(a) the normalised solution is defined on a half-line $\tau\to-\infty$. On $\cA$ we have $\Omega=0$ and at most one $N_i\ne0$, and $\cA$ is compact, since $N_i^2\le\frac43$ on it by the constraint. So the first statement of Theorem~\ref{thm:R} gives \eqref{eq:products}. By the second statement there is a Kasner limit point $p$ that is not a permutation of $(1,0,0)$. If its entries are not distinct, it is a permutation of $(-\frac13,\frac23,\frac23)$ by Lemma~\ref{lem:algebra}, and Lemma~\ref{lem:bridge} gives the limit point $p^\sharp$.
\end{proof}

Heinzle and Uggla \cite[Theorem~5.1 and Corollaries~6.2--6.3]{HU} give another proof of attraction for generic IX, with oscillation between at least three Kasner points and further accumulation if a Taub point occurs. Brehm \cite[Theorems~3--6]{Br} treats vacuum IX and VIII attraction and obtains particle horizons for almost every orbit. A count of three non-special limit points would, by itself, allow the three permutations of $(-\frac13,\frac23,\frac23)$; Lemma~\ref{lem:bridge} resolves this possibility. For generic type IX one can also argue directly from \cite[Proposition~6.1 and Lemma~18.1]{R01}. An antipodal limit point gives a special limit point by the Kasner map, hence infinitely many limit points on the circle. Only six have a repeated entry. The bridge argument applies also to type VIII under \eqref{eq:products}.

\begin{proof}[Proof of Corollary~\ref{cor:fluid}]
Corollary~\ref{cor:IXsupply} and Theorem~\ref{thm:X}(b).
\end{proof}

\subsection{Bianchi VIII}

\begin{proposition}\label{prop:VIIIsupply}
Let $(M,g)$ be of class $\cX$ and of type VIII, not of Taub type, and suppose that $n_jn_k\to0$ as $t\downarrow\tm$ for each of the three pairs $j\ne k$. Then $(M,g)$ has a Kasner limit point with three distinct entries.
\end{proposition}

\begin{proof}
By \cite[Theorem~5]{R00}, the $\alpha$-limit set of a vacuum Bianchi VIII solution that is not of Taub type contains a point of type I that is not special, that is, a Kasner limit point that is not a permutation of $(1,0,0)$. Conclude with Lemma~\ref{lem:algebra} and Lemma~\ref{lem:bridge}.
\end{proof}

\begin{remark}\label{rem:VIII}
For vacuum type VIII, Brehm \cite[Theorems~2, 4 and~5]{Br} proves that the attracting case is open, dense and of full measure in the indicated normalised state space. Besides the Taub case, the classification allows an exceptional asymptotic behaviour whose occurrence is left open in \cite[Question~6.1]{Br}. We retain product decay as a hypothesis of Proposition~\ref{prop:VIIIsupply}.
\end{remark}

\section{The two ends}\label{sec:ends}

\begin{lemma}\label{lem:two}
Let $(M,g)$ be time-oriented. Every $C^0$-extension of $(M,g)$ has a past witness or a future witness.
\end{lemma}

\begin{proof}
Let $O=\iota(M)$, an open set, and $q\in\partial O$. Take a chart centred at $q$ with $\gt=\eta$ at the origin and a ball in it on which every vector $v$ with $|v^0|>2|v'|$ is timelike. Let $q'=(-\epsilon,0)$ be in the ball. If $q'\in O$, consider the straight segment from $q'$ to $q$. If $q'\notin O$, choose a point of $O$ at Euclidean distance less than $\epsilon/4$ from $q$ and consider the straight segment from it to $q'$. In both cases the segment is timelike, including its end points, it starts in $O$ and it ends outside $O$. Let $\lambda_0$ be the first parameter at which it is not in $O$. The point there lies in $\partial O$, and before it the segment is the image of a timelike curve of $M$, which is future directed throughout or past directed throughout. In the first case the segment up to $\lambda_0$ is a future witness; in the second case, run backwards, it is a past witness.
\end{proof}

\begin{lemma}\label{lem:ends}
Let $a_i$ solve the vacuum equations \eqref{eq:field} on a maximal interval $(\tm,\tpl)$, and suppose $\theta>0$ on $(\tm,t_0]$. Then $\tm>-\infty$ and $\theta\to+\infty$ as $t\downarrow\tm$.
\end{lemma}

\begin{proof}
$(1/\theta)'\ge\frac13$ gives $\tm>-\infty$, and $\theta'\le0$ shows that $\theta$ has a limit at $\tm$. If the limit were finite, $\int\sum_iH_i^2\,\dd t=\theta(\tm)-\theta(t_0)$ would be finite, hence also $\int|H_i|\,\dd t$ over the bounded interval. Then the $a_i$ have positive finite limits, the $r_i$ are bounded, and the linear equations $H_i'=-\theta H_i-r_i$ give finite limits of the $H_i$. The solution could be continued beyond $\tm$.
\end{proof}

The expansion conclusion of Lemma~\ref{lem:ends} also holds for a maximal solution of the fluid equations with $\rho\ge0$, $2/3<\gamma<2$ and $\theta>0$ near its past end. Indeed $(1/\theta)'\ge1/3$ again makes the past interval finite. Since $\theta'=-\sum H_i^2-d\rho\le0$, a finite past limit bounds $\int\sum H_i^2\,\dd t$ and hence gives positive finite limits of the $a_i$. Also
\[
\rho(t)=\rho(t_0)\exp\Bigl(-\gamma\int_{t_0}^t\theta(s)\,\dd s\Bigr)
\]
has a finite limit. The linear equations $H_i'=-\theta H_i-r_i+e\rho$ then give finite limits of the $H_i$. The limiting data satisfy the constraint by continuity, so local existence extends the solution, contradicting maximality. This verifies the expansion assumption of Corollary~\ref{cor:fluid} for such maximal expanding fluid solutions.

\subsection{The homogeneous development}

Let $G$ be $SU(2)$ or the universal covering group of $SL(2,\R)$, and let $(h,k)$ be left-invariant vacuum initial data on $G$. We take the second fundamental form with respect to the future normal $T$, with sign $g(\nabla_X T,Y)$. Reversing the time orientation changes $k$ to $-k$. By \cite[Lemma~2]{R00} there is a left-invariant $h$-orthonormal frame $(e_i')$ with $[e_j',e_k']=b_ie_i'$ for cyclic $(i,j,k)$ in which $k$ is diagonal, and a vacuum metric of the form $-\dd t^2+\sum_ia_i(t)^2(\xi^i)^2$ on $I\times G$ that induces $(h,k)$ on the slice $\{t_*\}\times G$; here $I=(\tm,\tpl)$ is the maximal interval of existence of the solution of \eqref{eq:field} with $\rho=0$. All $b_i$ are different from $0$. Replacing $e_i'$ by $e_i=|b_jb_k|^{-1/2}e_i'$ and adjusting the order and the signs, we get \eqref{eq:brackets} with $\nu_i=\pm1$, and the metric has the form \eqref{eq:metric} with $a_i(t_*)=|b_jb_k|^{-1/2}$. The data are of Taub--NUT type (NUT type for Bianchi VIII) exactly if the solution is of Taub type, and this property is preserved by the equations \cite[Remark after Lemma~2]{R00}.

The metric is invariant under left translations, so it descends to $M=I\times N$ for every discrete subgroup $\Gamma\subset G$ with compact quotient $N=\Gamma\backslash G$, and the projection $I\times G\to M$ is an isometric covering that preserves $\partial_t$.

\begin{lemma}\label{lem:cauchy}
Each slice $\{t\}\times N$ is a Cauchy hypersurface of $(M,g)$. In particular $(M,g)$ is globally hyperbolic, and it is a globally hyperbolic development of the data that $(h,k)$ induce on $N$.
\end{lemma}

\begin{proof}
Along a causal curve $t$ is strictly monotone. On a band $[t_1,t_2]\times N$ with $[t_1,t_2]\subset I$ we have $h_t\ge L^{-2}h_{t_*}$ for some $L$, by compactness. So a causal curve, parametrised by $t$, is $L$-Lipschitz for the distance of $h_{t_*}$ on $N$ as long as it is in the band. If $t$ were bounded away from an end of $I$ along an inextendible causal curve, the curve would converge, by the Lipschitz bound and the compactness of $N$, and it could be extended. So $t$ takes every value of $I$ exactly once along every inextendible causal curve.
\end{proof}

\begin{lemma}\label{lem:gls}
Let $(M,g)$ be a smooth, connected, second countable, time-oriented, globally hyperbolic spacetime that is future timelike geodesically complete. Then no $C^0$-extension of $(M,g)$ in the sense of Definition~\ref{def:ext} has a future witness.
\end{lemma}

\begin{proof}
In \cite[Section~2]{GLS} a spacetime has a smooth connected paracompact manifold and a time-orientable metric. A $C^0$-extension there is a smooth isometric embedding as a proper subset of a spacetime of the same dimension with continuous metric. After choosing compatible time orientations, the future boundary consists of boundary endpoints of smooth future directed timelike curves on $[0,1]$ lying in the image on $[0,1)$ \cite[Definition~3.1]{GLS}. For a globally hyperbolic source of class at least $C^2$ that is future timelike geodesically complete, this boundary is empty by \cite[Theorem~3.6]{GLS}. We reduce to that case.

Let $\sigma$ be a future witness with end point $q=\sigma(1)$, let $W$ be a connected chart neighbourhood of $q$, and $Y=\iota(M)\cup W$. This is an open, connected and second countable subset of $\Mt$. Let $\widehat Y$ be the set of pairs $(y,\mathsf c)$ with $y\in Y$ and $\mathsf c$ one of the two halves of the cone of timelike vectors of $\gt$ at $y$. A vector field that is timelike near a point labels the two halves near that point; this makes $\widehat Y$ a manifold and the projection $\widehat Y\to Y$ a covering with two sheets. Give this possibly disconnected manifold the pulled-back metric and the time orientation specified by the chosen cone at each point. The map $\hat\iota(x)=(\iota(x),\text{the half that contains }\dd\iota(\text{future}))$ is a smooth isometric embedding that preserves the time orientation, and $\hat\sigma(r)=(\sigma(r),\text{the half that contains }\sigma'(r))$ is a smooth future directed timelike curve on $[0,1]$ with $\hat\sigma=\hat\iota\circ\iota^{-1}\circ\sigma$ on $[0,1)$. Its end point $\hat\sigma(1)$ is not in $\hat\iota(M)$, because $q\notin\iota(M)$, so it lies in the boundary of $\hat\iota(M)$. Replace $\widehat Y$ by its connected component that contains $\hat\iota(M)$. This component also contains the lifted witness by connectedness. It is Hausdorff and second countable, since a countable cover of $Y$ by evenly covered coordinate neighbourhoods lifts to countably many charts. Thus it and $M$ are paracompact, so we are in the situation of \cite{GLS}, and the point $\hat\sigma(1)$ belongs to the future boundary, which is empty by their theorem.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:IX} and \ref{thm:VIII}}

\begin{proof}[Proof of Theorem~\ref{thm:IX}]
Let $(M,g)$ be the development of the last subsection, on $N=\Gamma\backslash SU(2)$; every discrete subgroup of $SU(2)$ is finite. By \cite[Lemma~2]{R00} there is $t_0$ with $\theta>0$ on $(\tm,t_0)$ and $\theta<0$ on $(t_0,\tpl)$. By Lemma~\ref{lem:ends}, $\theta\to+\infty$ at $\tm$, so $(M,g)$ belongs to $\cX$. The data are not of Taub--NUT type, so the solution is not of Taub type, and Corollary~\ref{cor:IXsupply} and Theorem~\ref{thm:X}(a) show that no $C^0$-extension has a past witness.

The reversed spacetime, with the time function $-t$, the scale factors $\bar a_i(s)=a_i(-s)$ and the opposite time orientation, is a vacuum spacetime of the same form. Its expansion is $\bar\theta(s)=-\theta(-s)$, positive near its lower end $-\tpl$, so it belongs to $\cX$ by Lemma~\ref{lem:ends}, and it is not of Taub type. A future witness for $(M,g)$, run backwards, is a past witness for the reversed spacetime. So no $C^0$-extension has a future witness either, and by Lemma~\ref{lem:two} $(M,g)$ is $C^0$-inextendible.

By Lemma~\ref{lem:cauchy} and \cite[Theorem~2.8]{S16}, see also \cite{CBG}, $(M,g)$ embeds isometrically into the maximal globally hyperbolic development of the data on $N$, by a map that respects the initial hypersurface. The image is open. If it were not everything, it would have a boundary point, since the maximal development is connected, and the embedding would be a $C^0$-extension of $(M,g)$. So $(M,g)$ is the maximal development.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:VIII}]
First use the expanding time orientation, with time coordinate increasing towards the complete end. By \cite[Lemma~2]{R00} the development on $I\times G$ then has $\theta>0$ throughout and every causal geodesic is future complete. If the given data are contracting this is the development with data $(h,-k)$, obtained by reversing time. The ratios $H_i/\theta$ are unchanged by this reversal and the $n_i$ in the hypothesis are evaluated with positive expansion. Then $\theta\to+\infty$ at $\tm$ by Lemma~\ref{lem:ends}, $(M,g)$ belongs to $\cX$, and by hypothesis and Theorem~\ref{thm:X}(a) no $C^0$-extension has a past witness. Every geodesic of $M$ is the projection of a geodesic of $I\times G$ with the same affine parameter, so $(M,g)$ is future timelike geodesically complete, and by Lemmas~\ref{lem:cauchy} and \ref{lem:gls} no $C^0$-extension has a future witness. By Lemma~\ref{lem:two} the spacetime admits no continuous extension. This conclusion is independent of time orientation. Restore the orientation inducing the prescribed $k$ before applying \cite[Theorem~2.8]{S16}. The slice remains Cauchy by Lemma~\ref{lem:cauchy}, so the open-image argument for Theorem~\ref{thm:IX} identifies this development with the maximal one for the given data.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[What is used about the extension]
The comparison in Section~\ref{sec:compare} uses a smooth isometric embedding, a timelike witness and a Hausdorff target with a continuous metric near the endpoint. It requires no global time separation or causality condition on the extension.
\end{remark}

\begin{remark}[What is used about the dynamics]
Theorem~\ref{thm:X} needs convergence of the normalised state along one sequence to a vacuum Kasner state with three different exponents. No number, duration or order of Kasner epochs is prescribed. In Theorem~\ref{thm:IX}, Ringstr\"om's theorem and Lemma~\ref{lem:bridge} together give this sequence at each end.
\end{remark}

\begin{remark}[The other class A types]
For vacuum types I, II, VI$_0$ and VII$_0$ with nonzero expansion, Rendall's result as quoted in \cite[Theorem~2]{R00} gives a single type I point or a flat type VII$_0$ point as the $\alpha$-limit set, the latter only for a time-independent normalised solution. Theorem~\ref{thm:X}(a) applies whenever the required sequence exists. For instance, in type VII$_0$ take $\nu=(0,1,1)$ and $(a_1,a_2,a_3)=(t,1,1)$ for $t>0$. Then $b=(0,1/t,1/t)$, $r_i=0$ and $\theta=1/t$, so \eqref{eq:field} holds in vacuum, yet $\pi=(1,0,0)$ and $n=(0,1,1)$ throughout. Thus a limit of the exponents need not give a Kasner limit point (compare \cite[Proposition~10.1]{R01}). For an exact nonflat vacuum type I metric diagonal in the standard torus coordinates, see \cite[Corollary~12.2]{P4} and the distinctions in Section~\ref{sec:earlier}.
\end{remark}

\begin{remark}[Our universe]
The Bianchi applications concern spatially homogeneous solutions and their locally homogeneous quotients. Belinski\u{\i}, Khalatnikov and Lifshitz conjectured that a generic spacelike singularity behaves at each spatial point like a Mixmaster solution. Nothing is proved here about inhomogeneous oscillatory singularities, and the theorems do not show that the universe we live in began at an edge of spacetime.
\end{remark}

\end{document}